\documentclass[11pt,a4paper]{amsart}

\usepackage{amsthm}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{graphicx}
\usepackage{enumerate}
\usepackage{fullpage}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{definition}{Definition}
\theoremstyle{remark}

\title{Symbolic dynamics in the Mackey-Glass delay differential equation for the classical parameter values --- initial note}

\author{Anna Gierzkiewicz$^{1,2}$}
\author{Robert Szczelina$^{1,3}$}
\thanks{\tiny 1. Jagiellonian University in Krak\'ow, Poland; 2. \texttt{anna.gierzkiewicz@uj.edu.pl}, 3. \texttt{robert.szczelina@uj.edu.pl}}

\newcommand{\cover}[1]{\stackrel{#1}{\Longrightarrow}}

\begin{document}

\begin{abstract}
This is an initial note accompanying a computer-assisted proof (CAP) 
of symbolic dynamics in the Mackey--Glass delay differential equation (DDE)
for the classical parameter values. The details will be given in \cite{GSfull}.
\end{abstract}

\maketitle


\section{The result}

The Mackey--Glass equation 
\begin{equation}\label{eq:MG}
x'(t)=\beta \frac{x(t-\tau)}{1+x(t-\tau)^n}-\gamma x(t) \qquad  x(t) \in \mathbb{R}
\end{equation}
is one of the best known examples of the apparent chaos
in a scalar DDE \cite{MG}. Unlike ODEs, DDEs are in fact 
an infinite-dimensional (semi)dynamical system in the phasespace
$\mathcal{C} = C([-\tau,0], \mathbb{R})$ in the standard sense, 
that is, for any solution $x^{\phi} : [-\tau, t_{max}) \to \mathbb{R}$ of \eqref{eq:MG} with the initial segment $x|_{[-\tau, 0]} = \phi$,
we define $\varphi(t, \phi) := x^{\phi}_t$, which defines a (local) semiflow
on $\mathcal{C}$. Since $x^n$ with a non-integer $n$ is defined only for $x \geq 0$,
we consider \eqref{eq:MG} on the cone $\mathcal{C}^+$ of nonnegative functions, which 
is forward invariant (as $x' \geq -\gamma x$).

For the classical parameter values $\beta=2$, $\gamma=1$, $\tau=2$, $n=9.65$,
as shown first in \cite{MG}, starting with a general intial condition 
one can numerically obtain an apparent chaotic attractor. 
But to our knowledge, no rigorous proof 
of the chaotic dynamics in \eqref{eq:MG} has been given yet. 
In this note, we present a rigorous computer-assisted proof
of the following fact.



\begin{theorem}\label{th:main}
Consider Eq.~\eqref{eq:MG} with parameters $\beta=2$, $\gamma=1$, $\tau=2$, $n=9.65$. There exists a set $X \subset \mathcal{C}^+$,
compact sets $K_A, K_B \subset X$, $K_i \ne \emptyset$, 
$K_A \cap K_B = \emptyset$, $K = K_A \cup K_B$, 
and a continuous map $F : K\to K$ such that:
\begin{enumerate}[(i)]
	\item\label{enu:F} for every $x_0 \in K$ the solution of Eq.~\eqref{eq:MG} with 
    initial segment $x_0$ exists for all $t\geq 0$, and 
    \[F(x_0) := \varphi(t_F(x_0), x_0), \]
    where $t_F : K \to \mathbb{R}$ is continuous such that
	\[
	t_F(K_A) \subset T_A=[76.81531, 76.81532]\quad \textrm{and} \quad t_F(K_B) \subset T_B=[87.34696, 87.34697].
	\]
    
	\item\label{enu:semi} there exists a continuous surjection
    $\pi : K\to\Sigma_2^+=\{A,B\}^\mathbb{N}$ such that
    $\pi(x_0)_0=A$ iff $x_0 \in K_A$, 
    $\pi(x_0)_0=B$ iff $x_0\in K_B$, and 
    $\pi\circ F=\sigma\circ\pi$, where $\sigma : \Sigma_2^+ \to \Sigma_2^+$ is the shift map.
    
	\item\label{enu:per} for every periodic sequence 
    $\alpha\in\Sigma_2^+$ of the minimal period $k$ there exists
	$x_0\in K$ with $\pi(x_0)=\alpha$ and $F^k(x_0)=x_0$.     
\end{enumerate}
In consequence, the dynamics of Eq.~\eqref{eq:MG} 
on $K$ is chaotic, in the sense that it is semi-conjugated 
to a shift on two symbols.
\end{theorem}


\section{The method}

We use the method of covering relations between h-sets with tails 
from \cite{SZ24}, which is an extension of the earlier work \cite{GZ04}
to the setting of compact maps. In what follows, $\pi_X$ will be a projection
on subspace $X$, $\pi_i$ will be projection on $i$-th coordinate of $\mathbb{R}^d$,
$B_{d}$ will be the open unit 
ball centered at zero in $\mathbb{R}^d$, 
$\bar{B}_{d}$ will be closed ball and $\delta B_{d}$ its boundary (sphere).
For most time we will use $\| \cdot \|_{max}$ on $\mathbb{R}^d$, so balls would be interval boxes.

\subsection{Minimal theory}
We state the bare minimum for the explanation of the method.
For details see \cite{GSz,SZ24} and references therein.
\begin{definition}[Definitions~3 and 5 in \cite{GSz}]
Let $\mathcal{X} = \mathbb{R}^{d_N}\times \mathcal{X}_2$, $d_N\geq 2$ 
be a real Banach space.
\emph{A (horizontal) h-set with a tail} $N$ in $\mathcal{X}$,  
is a triple $N = (|N_1|, |N_2|, c_{N_1})$ where:
\begin{itemize}
\item $|N_1|$ is a compact subset of $\mathbb{R}^{d_N}$ (called a \emph{support} of the h-set);
\item a homeomorphism $c_{N_1} : \mathbb{R}^{d_N} \to \mathbb{R}^{d_N} = \mathbb{R} \times \mathbb{R}^{d_N-1}$ is such that
\begin{equation*}
c_{N_1}(|N_1|) = [-1,1] \times \overline{B}_{d_N-1}.
\end{equation*}
\item
$|N_2| \subset \mathcal{X}_2$ is a closed, convex and bounded set (the \emph{tail}).
\end{itemize}
We define also (the subscript $c$ means ``in good coordinates''):
\begin{eqnarray*}
c_N& = & (c_{N_1}, \operatorname{Id}) \\
N_c & = & [-1,1] \times \overline{B}_{d_N-1} \times |N_2| \\
N^-_c & = & \{-1,1\} \times \overline{B}_{d_N-1} \times |N_2| \\
N^l_c & = & \{-1\} \times \overline{B}_{d_N-1} \times |N_2| \\
N^r_c & = & \{+1\} \times \overline{B}_{d_N-1} \times |N_2| \\
N^+_c & = & [-1,1] \times \delta \overline{B}_{d_N-1} \times |N_2| \\
N^- & = & c_N^{-1}(N^-_c)  \text{\quad (the exit set)}\\
N^l & = & c_N^{-1}(N^l_c)  \text{\quad (the exit set -- left side)}\\
N^r & = & c_N^{-1}(N^r_c)  \text{\quad (the exit set -- right side)}\\
N^+ & = & c_N^{-1}(N^+_c)  \text{\quad (the entry set).}
\end{eqnarray*}
\end{definition}

Then we introduce the covering relation:
\begin{definition}[Cf. Lemma~26 in \cite{SZ24} and Lemma~8 in \cite{GSz}]\label{def:cover}
Let $\mathcal{X}$ be a Banach space, $X \subset \mathcal{X}$ be an ANR,
$N = (N_1, |N_2|, c_{N_1})$, $M = (M_1, |M_2|, c_{M_1})$ be
(horizontal) h-sets with tails in $X$
and $P : |N| \to X$ be a continuous and
compact map such that the following conditions apply
(with $P_c = c_M \circ P \circ c_N^{-1} : N_c \to \mathbb{R}^{d_M} \times \mathcal{X}_2$;
we write $\pi_s$ for the projection onto the stable coordinates $\mathbb{R}^{d_M-1}$):
\begin{enumerate}
\item[{\bf CC1.}]
	$\pi_{\mathcal{X}_2} P\left(|N|\right) \subset |M_2|$;
\item[{\bf CC2.}]
	Either ({\bf CC2a})\\
$\pi_1 P_c\left(N_c^l\right)\subset(-\infty,-1)$ and
$\pi_1 P_c\left(N_c^r\right) \subset(1,\infty)$,
or ({\bf CC2b})\\
$\pi_1 P_c\left(N_c^l\right)\subset(1,\infty)$ and 
$\pi_1 P_c\left(N_c^r\right)\subset(-\infty,-1)$.
\item[{\bf CC3.}]
	\[
	P_c\left(N_c\right) \cap \left([-1,1] \times \left(\mathbb{R}^{d_M-1} \setminus B_{d_M-1}\right) \times \mathcal{X}_2\right) = \varnothing.
	\]
\end{enumerate}
Then we say that \emph{$N$ $P$-covers $M$} and we will write $N \cover{P} M$.
\end{definition}

Conditions CC1--CC3 imply the covering relation in the sense of \cite{GZ04,SZ24}:
the required homotopy first, with $\pi_1 P_c$ fixed, deforms the stable part
linearly to $0$ and the tail to a fixed point of $|M_2|$ (by CC3 the stable part stays
in $B_{d_M-1}$ whenever $|\pi_1 P_c| \leq 1$, by CC2 the image of the exit set stays outside
the slab $|\pi_1|\leq 1$, and $|M_2|$ is convex), and then deforms $\pi_1 P_c$
linearly to $\pm 2\pi_1$. Note: the rigorous computations verify an even stronger
version: $\pi_{s} P_c\left(|N_c|\right) \subset \pi_s |M_c|$.

Now, the following Theorem describes how the dynamic
of the underlying system follows the chains of covering relations.
\begin{theorem}
\label{thm:itinerary}
Suppose that there occurs a loop of $m$ horizontal coverings between h-sets
with tails $M_i\subset\mathcal{X}$, $i=0,\dots,m-1$, with continuous and compact maps $P_i : |M_i| \to X$:
\begin{equation}\label{eq:loop}
M_0 \overset{P_{0}}{\Longrightarrow} M_1\overset{P_1}{\Longrightarrow} \dots \overset{P_{m-2}}{\Longrightarrow} M_{m-1} \overset{P_{m-1}}{\Longrightarrow} M_m = M_0\text{,}
\end{equation}
then there exists $x\in M_0$ such that $P_{m-1} \circ \ldots \circ P_0(x)=x$ and
\[
\text{for } i=1,\dots ,m-1: \qquad P_{i-1} \circ \ldots \circ P_0(x)\in M_{i}.
\]
\end{theorem}
The proof of Thm.~\ref{thm:itinerary} follows the same arguments that can be found
in \cite{GZ04,SZ24,GSz}, so we skip it here. Maps $P_k$ might be the same mappings,
as it was presented in \cite{GSz}, but the original definition \cite{GZ04}
allows for different mappings. We need this definition in our construction.

\subsection{The sets and the mappings}

All computations are done for the rescaled equation $y(s) = x(2s)$,
$y'(s) = -2y(s) + 4y(s-1)/(1+y(s-1)^n)$, with delay $1$.
We work in a space $\mathcal{X} = C^r_p \cap C^0 \subset \mathcal{C}$ with $p = 128$ grid points
per delay and order $r = 4$ (not to be confused with the exponent $n = 9.65$).
For details, see \cite{SZ24}. The important thing is that $\mathcal{X} \equiv \mathbb{R}^D \times \mathcal{X}_2$, $D = 1 + p(r+1) = 641$, and we can define h-sets with tails in that space. In addition, $\varphi(t, x) \in \mathcal{X}$ for all $x \in \mathcal{X}$, provided
$t \ge (r+1) \tau$.

We define a set $X \subset C^r_p \cap C^0$.
All our sets consist of positive functions: their values lie in $[0.38, 0.88]$
(see the program \texttt{check\_positivity} in \cite{proof}; moreover, the rigorous 
integrator stops with an error whenever an enclosure of a delayed value is not positive).
It is a thin h-set (box) lying on the attractor, and we define $F$ to be the 
return map to $X$ along two distinct loops, named $A$ and $B$ (Fig.~\ref{fig:boxes}).
A loop consists of several h-sets in $\mathcal{X}$ that form a chain of covering relations: 
\[Y_i \cover{P_{Y,i}} Y_{i+1} \text{ for all }Y \in \{A, B\} \qquad P_{Y,i} : S_{Y,i} \to S_{Y,i+1}, \] 
where $P_{Y,i}(x) = \varphi(t_{Y,i}(x), x)$ and $t_{Y,i}(x)$ is the time of
the first upward (transversal) crossing of the section $S_{Y,i+1}$ after time $(r+1)\tau$;
here $S_{Y,i} \subset \mathcal{X}$ are carefully chosen
hyperplanes of codimension $1$, and $Y_{i} \subset S_{Y,i}$.
The loop $A$ consists of $7$ coverings through the $6$ sets $A_1,\dots,A_6$,
while $B$ consists of $8$ coverings through the $7$ sets $B_1,\dots,B_7$.
Both loops pass close to the point $p_*$ which is an initial segment
of a periodic solution to \eqref{eq:MG} (with period $\approx 2.633$ in the
time of the rescaled equation, i.e.\ $\approx 5.27$ in the original time),
approach it along the stable direction and leave it along the one-dimensional 
unstable manifold. The sets are chosen such that the loop $B$ comes closer to 
$p_*$ than the loop $A$ and needs one step more to return to $X$. Of course, 
the symbol $A$ or $B$ records which loop is taken. To enter the loop,
we start with $X \subset S_X$ and we compute its image by Poincar\'e maps
$P_{X,A} : S_X \to S_{A,1}$ and $P_{X,B} : S_X \to S_{B,1}$.
To exit the chains, we compute two additional maps:
$P_{A,X} : S_{A,6} \to S_{X}$ and $P_{B,X} : S_{B,7} \to S_{X}$.
See Fig.~\ref{fig:boxes} to see the general location of the boxes.

\begin{figure}[ht]
	\centering\includegraphics[width=0.92\textwidth]{boxes_attractor}
	\caption{\label{fig:boxes}The sets of the horseshoe on the attractor (non-rigorous picture: the sets themselves are too small to be visible).
	(a)~The attractor on a Poincar\'e section in the first two principal components (PC), and the crossings of the section by loop A (blue)
	and loop B (orange); the fixed point $p_*$ is marked with a black star. 
    Since the maps $P$ must have return time $> (r+1)\tau$, each map $P$ is
    the first upward intersection with the appropriate section after that time and earlier intersections are not counted. To see the whole dynamics (with intermediate steps), look at the empty dots.
    \textbf{Inset:} the set $X$ and the pieces $A_0$ and $B_0$ of $X$ that are mapped to $A_1$ and $B_1$.
	(b)~The passage near $p_*$ (logarithmic scale!). (c)~Time series of the two loops as they pass the respective sets. Vertical lines mark the times of entering the consecutive sets. The loop for $B$ (orange) has one extra set to visit. 
    \textbf{Note:} this image is LLM generated. We are working on making better pictures.}
\end{figure}

Note 1: the periodic point $p_*$ is the initial segment of one of the periodic solutions whose existence was established in \cite{SZ24}. 

Note 2: The finite dimensional part of the space $C^r_p = \mathbb{R}^D \times \mathcal{X}_2$
is large ($D = 641$), therefore it is not feasible to present the full data. 
In the figures and in the text we only present a general idea of the 
construction of the sets. We will show more details in a full paper \cite{GSfull}.

\subsection{The coverings and the idea of a proof}

In our computer assisted proof, we verify the following set of coverings
(we skip the maps):
\[
X\Rightarrow A_1\Rightarrow\dots\Rightarrow A_6\Rightarrow X\text{,}\qquad X\Rightarrow B_1\Rightarrow\dots\Rightarrow B_7\Rightarrow X\text{,}
\]
each with one unstable direction.

The parts of $X$ which are mapped across $A_1$ and across $B_1$ are disjoint, 
i.e. the pre-images $A_0 = P^{-1}_{X,A}(A_1)$ and $B_0 = P^{-1}_{X,B}(B_1)$ are disjoint.
Note that this does not follow from $A_1 \cap B_1 = \varnothing$, since the maps
$P_{X,A}$ and $P_{X,B}$ go to different sections. Instead, we cover $X$ by $50$ pieces
in the unstable coordinate $z_1 \in [-w_X, w_X]$ and check that
the pieces of $X$ whose images can meet $A_1$ and those whose images can meet $B_1$
form disjoint families (pieces $33$--$41$ and $9$--$17$ out of $50$). 
Hence $A_0$ and $B_0$ lie in disjoint bands of $X$.

Now, for any periodic $\alpha \in \Sigma_{2}^+$ of minimal period $k$
we can construct a chain of coverings:
\[
X \cover{} {\alpha_0}_{1} \cover{} {\alpha_0}_{2} \ldots \cover{} X \cover{} {\alpha_1}_{1} \ldots \cover{} X \cover{} \ldots \cover{} {\alpha_{k-1}}_1 \cover{} \ldots \cover{} X
\]
From the itinerary lemma (Thm. \ref{thm:itinerary}), and by the construction of
the maps $P$ this chain is realized by a periodic solution of \eqref{eq:MG}. The statement of Theorem~\ref{th:main} now follows from the standard arguments (cf. \cite{GZ04, SZ24, GSz}).


\subsection{Finding the sets}

The main difficulty in finding the right sets was the strong expansion 
along the \textbf{whole} loops (by the factors $1.2\cdot10^{4}$ and
$5.1\cdot10^{4}$, for $A$ and $B$, respectively) together with the strong 
folds of the attractor, as can be seen in Fig.~\ref{fig:boxes}. 
All sets are tiny and they must be so in order to reduce the impact of the computation
errors and to reduce the need to subdivide the sets, as it is not feasible in the space of dimension $D=641$. They have half-widths $(1$ to $2.6)\cdot10^{-5}$ in the unstable
direction, and their stable radii are of order $10^{-7}$ to match the error of the rigorous integration. To make sure that the error of the computation of the 
Poincar\'e maps is within the reasonable error bounds from other parts of the
computation,  every set lies in its own \emph{time-optimal} section $S$, chosen so that the return time is constant to the first order, i.e. $t_P(x_0 + h \cdot dx) = t_0 + O(h^2)$, $\|dx\|=1$. This makes the proof a little unusual, and makes its
formulation a little bit more complicated than using sets on the same section
and just one Poincar\'e map.

To find the right sets we have used scripts generated with the help 
of the frontier LLM Claude (Anthropic). Claude was tasked with finding 
and verifying the initial set of coverings. We have reviewed the code of the proof.
An independent, human-written check of the covering relations is included in 
the repository \cite{proof}; it does not yet cover all the conditions 
(e.g.\ the checks of the section crossings), and its complete version will be 
described in \cite{GSfull}.

As a side note, we would like to point out that CAPs and rigorous 
computations seem to be an ideal field for employing
LLMs, as they state clear and verifiable goals, that are formed in the language of
a computer program, that can steer a LLM to a proper solution. The LLMs can 
also write their own programs to verify new ideas. 

We believe that the final CAP should be written by a human. 
LLM is a great tool for doing any tedious work, but its output,
if not verified, is still prone to hallucinations. We will
discuss the issues we have run into in this project in the full 
publication. Since we do not yet have a method to automatically verify
formally the correctness of the code (e.g. LEAN, Rocq, etc.), or its correspondence to the statement of the theorem it is supposed to prove, we should always check all CAPs with an independent human  implementation. 

\subsection{The computer assisted proof}

The computations use the rigorous integrator from \cite{SZ24}. 
The programs and data are available
online \cite{proof}. The computer-assisted part of the proof is the rigorous computation by the program \texttt{phat\_image} and the comparisons in \texttt{verify\_graph.py}. 
We release the full code that was generated by Claude. An independent, human-written check of the covering relations (\texttt{human\_check}) is now included in the repository. It is being completed to check other conditions too and will be described in \cite{GSfull}.

\section*{Acknowledgment}
During the preparation of this work, we used Claude (Anthropic) 
Opus 5.5 mostly to devise strategies, generate code, and automatically run experiments. We also used it for some editing assistance and formatting when 
preparing manuscripts related to this work.
After using this tool, we always review and edit the content 
as needed, and we take full responsibility for the publications resulting 
from this research. We release Claude generated computer codes as they are, together 
with the human-written check. 

AG and RS research was funded in whole by National Science Centre (NCN), Poland,
grant no. 2023/49/B/ST6/02801. For the purpose of Open Access, the authors have applied
a CC-BY public copyright license to any Author Accepted Manuscript (AAM)
version arising from this submission.


{\footnotesize
\begin{thebibliography}{1}

\bibitem{GSfull}
A.~Gierzkiewicz and R.~Szczelina.
\newblock Symbolic dynamics in the {M}ackey--{G}lass equation for the classical
  parameter values.
\newblock In preparation, 2026.

\bibitem{proof}
A.~Gierzkiewicz and R.~Szczelina.
\newblock A topological horseshoe in the {M}ackey--{G}lass equation --
  computer-assisted proof, {C}++ source code and data, version 1.1.
\newblock Zenodo, \url{https://doi.org/10.5281/zenodo.24984716}; repository
  \url{https://github.com/agierzkiewicz/mg-horseshoe}, 2026.

\bibitem{GSz}
Anna Gierzkiewicz and Robert Szczelina.
\newblock Sharkovskii theorem for infinite dimensional dynamical systems.
\newblock {\em Communications in Nonlinear Science and Numerical Simulation},
  146:108770, 2025.

\bibitem{MG}
M.~C. Mackey and L.~Glass.
\newblock Oscillation and chaos in physiological control systems.
\newblock {\em Science}, 197:287--289, 1977.

\bibitem{SZ24}
R.~Szczelina and P.~Zgliczy\'nski.
\newblock High-order {L}ohner-type algorithm for rigorous computation of
  {P}oincar\'e maps in systems of delay differential equations with several
  delays.
\newblock {\em Found. Comput. Math.}, 24:1389--1454, 2024.

\bibitem{GZ04}
P.~Zgliczy\'nski and M.~Gidea.
\newblock Covering relations for multidimensional dynamical systems.
\newblock {\em J. Differential Equations}, 202:32--58, 2004.

\end{thebibliography}
}
\end{document}